\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=.87in,vmargin=.91in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\ifdefined\XeTeXversion
\DeclareFontShape{TU}{lmr}{m}{it}{<->"[lmroman10-italic]:mapping=tex-text"}{}
\fi
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue,
pdfauthor={Abhishek Anand},
pdftitle={One quantum message versus unlimited classical interaction for a total Boolean function}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\TV}{\operatorname{TV}}
\begin{document}
\begin{center}
{\Large\bfseries One quantum message versus unlimited classical interaction\\[2pt]
for a total Boolean function\par}
\vspace{.65em}
{\large Abhishek Anand\par}
{\small California Institute of Technology, Pasadena, CA, USA\par}
\medskip
\fbox{\parbox{.89\linewidth}{\small\raggedright
\textbf{Note.} The proof grew out of a series of exchanges with OpenAI's
GPT-6.2-Astra. The model developed the argument, formalized the main
theorem in Lean, and drafted the manuscript. We are still working through
parts of the proof and preparing a human-written exposition.}}
\end{center}
\begin{abstract}
We construct a total Boolean function on $n$ bits per party that Alice
and Bob can compute with bounded error using one message of $O(\log n)$
qubits and no shared entanglement. Every classical protocol with the
same error bound requires $\Omega((n/\log n)^{1/4})$ bits, even with
public randomness and arbitrarily many rounds.
\end{abstract}

\section{Introduction}

Klartag and Regev~\cite{kr} showed that for a partial Boolean function,
a single quantum message can be exponentially cheaper than any randomized
classical protocol, even with arbitrarily many rounds. We prove the
analogous result for a total Boolean function.

\begin{theorem}\label{thm}
For every sufficiently large $n$, some total Boolean function $f$
on $n$ bits per party satisfies
\[
 Q^1(f)=O(\log n)
 \qquad\text{and}\qquad
 R(f)=\Omega\bigl((n/\log n)^{1/4}\bigr).
\]
\end{theorem}
Here $Q^1$ counts qubits in one message from Alice to Bob without
shared entanglement. $R$ counts classical bits with public randomness
and any number of rounds. Both allow worst-case error $1/3$.

For search problems, where several outputs may be valid, such separations
were known~\cite{gavrel,ggjl}. Pelagic Fourier Fishing achieves the optimal
$k$ qubits versus $\Omega(2^k)$ bits~\cite[Theorem~1.1]{adgg}.
For a total Boolean function, Gavinsky~\cite{gav} obtained an exponential
separation using a quantum message followed by a classical reply.

Our starting point is the one-way separation in~\cite{oneway}. Alice
holds polynomials $X,Y$. Bob wants to test $X+L(Y\circ g)=Z$ for
polynomials $L,Z$ and a linear map $g$ of his choice. Two classical
messages make this easy. Bob sends $g$, and Alice returns $X(v)$ and
$Y(gv)$ at a public random point $v$. Bob checks the identity there.
The error is small by Schwartz--Zippel, and the cost is $O(\log n)$ bits.

This suggests giving Bob a list of tests. He can still tell Alice which
values he needs for any particular test. The difficulty is to detect a
single passing test hidden anywhere in the list.

On the quantum side, the measurement of~\cite{gav} lets Bob check $m$
tests on one message if each accepts true identities with certainty and
false ones with probability at most $1/(20m)$. Repeating the original
test would cost an extra factor of $\log m$. We change the identity
so Bob can compare a whole cycle of values at once.

\section{The function}

Fix a large prime $p$, put $F=\F_q$ with $q=p^{10}$, and let $a=p^3$.
Alice holds a homogeneous polynomial $X$ of degree $2a$ in two variables.
Each of Bob's $m=\lfloor p/100\rfloor$ tests specifies a line
$g(z)=u+zv$ in $F^2$ and univariate polynomials $Z,L$ with
$\deg Z\le2a$ and $\deg L\le a$. Bob asks whether the ratio
\[
 H(z)=\frac{X_g(z)-Z(z)}{L(z)},\qquad X_g(z)=X(g(z)),
\]
has period one on any of his lines. The output is one exactly when
$H(z+1)=H(z)$ in $F(z)$ for at least one test. Tests with linearly
dependent $u,v$ or $L=0$ fail by convention.

\section{The quantum message}

Alice sends the quantum fingerprint~\cite{bcwdw} of her evaluation table,
\[
 |\psi_X\rangle=q^{-1}\sum_{x\in F^2}|x\rangle|X(x)\rangle .
\]
This costs $\lceil\log_2(q^3)\rceil$ qubits. We describe a projector
for each test, taking the zero projector for an invalid test.

\paragraph{One line.}
Translation by one partitions $F$ into cycles $z+\F_p$. Bob wants
to check whether shifting around these cycles preserves the labels $H(z)$.
Outside the span of $v$, every point is uniquely $x=tg(z)$ with
$t\ne0$. Its label is $t^{2a}X_g(z)$ by homogeneity. On cycles avoiding
the roots of $L$, Bob applies the permutation
$y\mapsto(t^{-2a}y-Z(z))/L(z)$ to the label. He now has basis states
$|t,z\rangle|H(z)\rangle$.

Define $U$ in this basis by shifting $z$ by one, leaving the label alone.
Let $U$ fix every exceptional basis vector (points in the span of $v$
or on cycles meeting a root of $L$). Since $U^p=I$, the average
\[
 P=\frac1p\sum_{j=0}^{p-1}U^j
\]
is the orthogonal projector onto the fixed space of $U$. We view $U$
and $P$ in the original basis by undoing the relabeling. If the identity
holds then $P\psi_X=\psi_X$.

Otherwise each nonzero $j\in\F_p$ generates the same cycles, so
$H(z+j)=H(z)$ fails as an identity. Clearing denominators gives a
nonzero polynomial of degree at most $3a$. The overlap
$\langle\psi_X|U^j|\psi_X\rangle$ counts the fraction of points whose
labels agree after the shift. Outside the exceptional points this
contributes at most $3a/q$. The span of $v$ has mass $1/q$, and at
most $pa$ values of $z$ lie on exceptional cycles. Including the zero shift,
\[
 \langle\psi_X|P|\psi_X\rangle\le
 \frac1p+\frac{1+pa+3a}{q}\le\frac1{20m}.
\]

\paragraph{The list.}
Following~\cite[Section~3.1]{gav},
Bob accepts on the eigenspaces of $S=\sum_i P_i$ with eigenvalue at least
$1/4$. If all tests fail, he accepts with probability at most
$4\langle\psi_X|S|\psi_X\rangle\le1/5$. If $P_i\psi_X=\psi_X$, the
rejecting projector $E$ satisfies $EP_iE\le ESE\le E/4$. Hence
$\|EP_i\|^2\le1/4$, which bounds the rejection probability.

\section{The classical lower bound}

One valid test is still easy. Bob sends $g(z),g(z+1)$ for uniform $z$,
and Alice returns the two values of $X$. Bob checks the identity
after clearing denominators, with error at most $3a/q$.
We hide a passing test at a random position in the list.

\paragraph{Hiding one test.}
Draw $X$ uniformly. For a \emph{reference} test, independently draw
a random line $g(z)=(z,\lambda+sz)$ with uniform $s\in F$ and
$\lambda\in F^\times$, a uniform nonzero $L$, and a uniform $Z$.
To \emph{plant} a test, replace $Z$ by
\[
 Z=X_g+L(B\circ\pi),\qquad \pi(z)=z^p-z,
\]
where $B$ is an independent uniform polynomial of degree at most $p^2$.
This fits the degree bound and always passes since $\pi(z+1)=\pi(z)$.
A reference test passes with probability at most $1/q$. Indeed, fix
any $z$ with $L(z)L(z+1)\ne0$. The two values of $Z$ there are
independent and uniform, so the two values of $H$ agree with probability $1/q$.

\begin{lemma}[One test]\label{leak}
For some constant $\gamma>0$ and all sufficiently large $p$, let $M$
be any encoding of $X$ in at most $\gamma p$ bits. The planted and
reference laws of $(M,g,L,Z)$ have total variation distance at most $1/6$.
\end{lemma}

Suppose Alice reveals a few values of $X$ in distinct directions.
Each direction usually meets Bob's line, and the intersection points
usually lie on distinct cycles away from the zeros of $L$. Since $\pi$
separates the cycles, interpolation lets $B$ mask these values independently.
Appendix~\ref{app:leak} handles arbitrary messages.

\paragraph{Hiding one test in a list.}
If we fix the coins and Bob's list, Alice can compute the whole transcript herself.
We can thus apply Lemma~\ref{leak} to the transcript as a message from
Alice. The only complication is that Bob's list helped select this
message. A concentration bound over the possible transcripts controls
this dependence.

\begin{lemma}[From one test to a list]\label{list}
Let $X$ be Alice's input and let Bob's list $Y$ consist of $m$
independent samples from $\mu$, independent of $X$. Assume finite
alphabets and full support for $\mu$. Plant by replacing one uniformly
chosen entry with a fresh draw from a distribution $K_X$.
Suppose that for every $(c+1)$-bit encoding of $X$, its joint law
with a draw from $K_X$ is within total variation $\varepsilon$ of its
joint law with an independent draw from $\mu$. Then planting changes the law of any $c$-bit
transcript, including Bob's output, by at most
$\varepsilon/\ln 2+(c+1)/m$ in total variation.
\end{lemma}

\begin{proof}
Fix the coins, append the output, and write $T$ for the transcript.
All expectations below use the reference law. Each leaf $t$ is a
rectangle $A_t\times B_t$. Let $P_t$ be the law of a fresh planted
entry given $X\in A_t$, ignoring null leaves. Write
\[
 d_t(y)=\bigl(1-P_t(y)/\mu(y)\bigr)_+,\qquad
 a_t=\E_\mu d_t=\TV(P_t,\mu).
\]
For each fixed list, $T$ encodes $X$ in $c+1$ bits and its nonempty
fibers are the corresponding $A_t$. The one-test hypothesis therefore
gives $\E a_T\le\varepsilon$ after averaging over lists.

The planted-to-reference likelihood ratio on inputs is
$m^{-1}\sum_i K_X(Y_i)/\mu(Y_i)$. Given $Y$ and $T=t$, the reference
law of $X$ is just its law conditioned on $A_t$. Averaging over $X$
therefore gives
\[
 \frac{\Pr_{\rm planted}[T=t,Y=y]}{\Pr_{\rm reference}[T=t,Y=y]}
 =\frac1m\sum_i\frac{P_t(y_i)}{\mu(y_i)} .
\]
Total variation is the expected shortfall of this ratio below one.
It bounds the transcript distance and is at most
$\E[m^{-1}\sum_i d_T(Y_i)]$.

For fixed $t$, independence and $2^u\le1+u$ on $[0,1]$ give
$\E 2^{\sum_i d_t(Y_i)}\le(1+a_t)^m\le e^{ma_t}$.
Even when the transcript depends on the list,
\[
 \E\big[2^{\sum_i d_T(Y_i)}e^{-ma_T}\big]
 \le\sum_t \E\big[2^{\sum_i d_t(Y_i)}e^{-ma_t}\big]\le2^{c+1}.
\]
Jensen's inequality gives
$\E[m^{-1}\sum_i d_T(Y_i)]\le\E a_T/\ln 2+(c+1)/m$.
Use $\E a_T\le\varepsilon$ and average over the coins.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
A planted list always passes. A reference list passes with probability
at most $m/q$. Worst-case error $1/3$ thus requires an acceptance gap
of at least $1/3-m/q$. Yet whenever $c+1\le\min(\gamma p,m/64)$,
Lemmas~\ref{leak} and~\ref{list} bound the gap by
$1/(6\ln 2)+1/64<1/3-m/q$. This proves the $\Omega(p)$ lower bound.

Each party's input fits in $O(p^4\log p)$ bits, since there are $O(p)$
tests of $O(p^3)$ field elements each. By Bertrand's postulate we can
fit both inputs in $n$ bits with $p=\Theta((n/\log n)^{1/4})$.
Decode each string modulo the size of the corresponding input set.
This gives a total Boolean function and realizes every algebraic input.
\end{proof}

\paragraph{Formal verification.}
We formalized Theorem~\ref{thm} in Lean using product-space
hypercontractivity from~\cite{buh}. See \emph{unconditional\_separation}
in \emph{OneWay/InteractiveSeparation.lean}. The formal proof obtains
the $1/6$ bound in Lemma~\ref{leak} for $p\ge2^{30}$ and message length
$c+1$ whenever $2^{24}c<p$.

\clearpage
\appendix
\section{Proof of the one-test bound}\label{app:leak}

A message may reveal $X$ at a few points, or even reveal derivatives.
We collect this information in a polynomial residue. The random line
puts the points on different cycles, so $B$ can mask the residue.
We then use the Fourier estimate of~\cite[Appendix A]{oneway} to
handle the remaining coefficients. All error estimates below are uniform.

Write $S_d$ for the homogeneous binary forms of degree $d$, identified
with polynomials of degree at most $d$ by setting the first variable
to one. A divisor $D$ is a nonzero form up to scaling. Fixing a form
in $S_d$ modulo a divisor of degree $t\le d$ means fixing a coset of $D S_{d-t}$.
This fixes $t$ field coordinates. Coprime residues are independent under
the uniform law whenever the total degree is at most $d$, by interpolation.

\paragraph{What the message fixes.}
Let $C$ be the largest even integer at most $p/100$ and take
$\gamma$ small enough that the message has at most $C/2$ bits.
We use the partition from~\cite[Appendix B]{oneway}. Inside a residue
fiber, it partitions any set up to a remainder of density below $\eta$.
Each piece fixes at most $\log_\alpha(1/\eta)$ further coordinates by a
residue, has density at least $\eta$ in its fiber, and fixing $s$ more
coordinates by a residue increases this density by at most $\alpha^s$.
Indeed, repeatedly remove the part in a subfiber maximizing the remaining
density divided by $\alpha^t$ for $t$ added coordinates, allowing $t=0$.

Apply this with $(\alpha,\eta)=(2,2^{-C})$ to each message class.
The discarded mass is at most $2^{-C/2}$. Fix a piece with divisor
$D$ of degree $t\le C$. Let $\nu$ be uniform on the piece and $P_0$
uniform on its fiber, so $d\nu/dP_0\le2^C$.

Completing a point to its cycle can add $p-1$ constraints. To keep the
density nearly constant over $2pC$ further constraints, partition the
piece again inside its fiber with
\[
 \alpha=2^{1/p^2},\qquad \eta=2^{-2C},\qquad
 \alpha^{2pC}\le K:=2^{1/50}.
\]
This loses at most $2^{-C}$ of $\nu$. Each new divisor $H$ is a
multiple of $D$ of degree at most $h=C+2Cp^2$.

\paragraph{Completing the cycles.}
Both partitions precede the choice of $g$. Now express all forms in
the coordinates of $X_g$. A direction of slope $u$ meets the line
$(z,\lambda+sz)$ at $z=\lambda/(u-s)$, with infinity sent to zero.
Discard a second piece if any root of $H$ over the algebraic closure
hits the pole $s$, or two distinct roots land on the same cycle.
The first event costs at most $h/q$. Away from the pole, varying
$\lambda$ makes any given pair differ by a nonzero element of $\F_p$
for at most $p-1$ choices. Thus the expected loss is at most
$h/q+h^2(p-1)/(q-1)=o(1)$. Let $\nu_g$ be the surviving part of $\nu$.

Suppose some piece survives. The fibers of $\pi(z)=z^p-z$ are the cycles.
Let $D_0$ be the image of $D$ under $\pi$, keeping multiplicities.
It has degree $t$ and is defined over $F$ by Frobenius symmetry.
Write $\pi^*G(u,v)=G(u^p,v^p-vu^{p-1})$. Since $\pi'=-1$,
$D'=\pi^*D_0$ is the product of the $p$ translates of $D$ up to scale.

Under $P_0$, the planted $Z$ is uniform for every $L$ coprime to $D$.
Indeed, $\pi^*B\bmod D$ is uniform because the kernel
consists of multiples of $D_0$ and $\deg D_0=\deg D=t\le p^2$.
Multiplication by such an $L$ preserves uniformity. This masks the
fixed residue of $X_g$, and the free coefficients fill each coset
uniformly. A union bound over the factors of $D$ excludes only an
$O(t/q)$ fraction of multipliers.

We compare the surviving law $\nu_g$ with this ideal law $P_0$.
The comparison need only hold on a few complete cycles at a time.
Specifically, for any divisor $G$ of degree $r\le C$ and any fiber
$J$ fixing the residue modulo $D'\pi^*G$ inside the first fiber, we claim
\[
                 \nu_g(J)\le K_r P_0(J),\qquad K_r=K(1+2p)^r .
\]
For a compatible surviving second fiber, the common modulus is
$DR=\gcd(H,D'\pi^*G)$. Let $E_R$ fix the residue modulo $DR$ given
by $J$. By interpolation the fraction of that second fiber lying in
$J$ is $P_0(J)/P_0(E_R)$. Indeed the constraints agree on their gcd
and combine modulo their lcm, of degree at most $h+2pC\le2a$.
The second partition increases this fraction by at most $K$.
All pieces with this $R$ lie in $E_R$, of $\nu$-mass at most
$2^{\deg R}P_0(E_R)$ by the first partition.

It remains to sum $2^{\deg R}$. Since $H$ misses every other translate
of $D$, we have $R\mid\pi^*G$. Over each root of $G$ of multiplicity
$e$, $R$ can use at most one of the $p$ lifts, with multiplicity at
most $e$. It has no root at infinity. Thus each root contributes at
most $1+p\sum_{j=1}^e2^j\le(1+2p)^e$, proving the claim.

\paragraph{Mixing in the remaining coefficients.}
Condition under $P_0$ on $X_g\bmod D'$ and, independently, on
$B\bmod D_0$. For representatives $X_0,B_0$ we have
\[
 X_g=X_0+D'A,\qquad B=B_0+D_0 B',\qquad
 Z=X_0+L\pi^*B_0+D'(A+L\pi^*B').
\]
Here $A\in S_d$ and $B'\in S_k$ are independent uniform forms,
$k=p^2-t$ and $d=a+pk$. On this slice let $w(A)$ be $d\nu_g/dP_0$,
without renormalizing. The claim gives
$\E[w\mid A\bmod\pi^*G]\le K_r$ for each prescribed residue,
since the reference slice has uniform free coefficients.
In particular $\E w\le K_0$ and $0\le w\le 2^C$.

Temporarily draw $L$ uniformly from all of $S_a$.
Let $w_L$ be the density of $A+L\pi^*B'$ under weight $w(A)$,
relative to uniform on $S_d$. It suffices to prove
\begin{equation}\label{mix}
                  \E_L\|w_L-\E w\|_2^2=o(1).
\end{equation}
Indeed, fix any $[0,1]$-valued test of the message and $(g,L,Z)$.
By Cauchy--Schwarz, \eqref{mix} lets us replace $w_L$ on each slice by
its mean at an average cost of $o(1)$. Since $\E w\le K$, averaging
over the slices bounds acceptance by $K$ times acceptance under $P_0$,
plus $o(1)$. Under $P_0$, $Z$ is uniform for almost every $L$.
Conditioning on $L\ne0$ and restoring discarded mass costs
$o(1)$. Thus planted acceptance is at most $K$ times reference
acceptance plus $o(1)$, giving total variation at most $K-1+o(1)<1/6$.

\paragraph{Which Fourier coefficients survive?}
For a linear functional $u\in S_d^*$ put $r(u)=\operatorname{rank}(B'\mapsto
[L\mapsto u(L\pi^*B')])$. Fix a nontrivial additive character of $F$
to identify these frequencies with characters of $S_d$.
Averaging over $B'$ kills the coefficient at $u$ unless
$u(L\pi^*B')=0$ for every $B'$. This imposes $r(u)$ independent
linear conditions on $L$. Parseval gives
\[
 \E_L\|w_L-\E w\|_2^2=\sum_{u\ne0}q^{-r(u)}|\widehat w(u)|^2 .
\]
For $r=r(u)\le C$, the kernel in $S_k$ has dimension $k+1-r$.
The greatest common divisor $G$ of its forms has degree $s\le r$. After division by $G$,
choose two coprime forms in the resulting space. A second form can
avoid all roots of a nonzero first one since $k<q$ and each root excludes a
proper linear subspace. Their pullbacks are coprime of degree
$e=p(k-s)\le a$. Their spaces of $S_a$-multiples intersect in the
multiples of their product, so their sum has dimension
$2(a+1)-(a-e+1)=a+e+1$ and equals $S_{a+e}$.
Consequently $u$ vanishes on $(\pi^*G) S_{d-ps}$, so it depends only
on the residue modulo $\pi^*G$. Rank zero gives only the constant character.

\paragraph{Bounding the low ranks.}
We use the argument of~\cite[Appendix A, proof of Lemma~4]{oneway}
in the following form. Take a downward-closed
family of sets of at most $r$ coordinates, each coordinate valued in
a finite vector space over $F$. Suppose the coordinates in any union of $C$ such
sets are independent and uniform. If $0\le w\le2^C$ and conditioning
on any assignment to one set gives mean at most $K_r$, then
\[
 \sum_\chi |\E[w\overline{\chi}]|^2\le4K_r^2(16C)^{2r},
\]
summing over product characters supported on these sets. The argument
there uses only this independence to transfer the $C$th moment and
closure under subsets for the derivative bound. For odd characteristic
use conjugated Fourier coefficients, so conjugate terms still pair to
give real polynomials. Different digit sizes are projections of a
common uniform alphabet in the hypercontractive inequality~\cite{klm}.

Here the coordinates are digits on the quotient line. At a monic
irreducible $P$ of degree $j$, take the base-$P(z^p-z)$ digits of
$A(1,z)$. Each digit has $pj$ field coordinates and costs $j$.
At infinity take successive blocks of $p$ leading coefficients, each
of cost one. A prefix takes initial segments at several points.
A prefix of cost $s$ fixes exactly a residue modulo $\pi^*G$ for a
divisor of degree $s$.

Use all sets contained in prefixes of cost at most $r$. Any $C$ such
prefixes fit in one of cost at most $Cr$, giving independence by
interpolation since $pCr\le d$. Completing to a prefix and averaging
gives the conditional bound $K_r$. By the rank argument, every
rank-$r$ character is a product character on such a prefix. Distinct
frequencies give distinct characters. Applying the estimate and using
Parseval for ranks above $C$ gives
\[
 \E_L\|w_L-\E w\|_2^2
 \le 4K^2\sum_{r=1}^C
 \left(\frac{(16C(1+2p))^2}{q}\right)^r+\frac{4^C}{q^{C+1}}=o(1).
\]

This proves \eqref{mix} and hence Lemma~\ref{leak}.\hfill$\square$

\end{document}